\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Paw}{\mathrm{Paw}}
\newcommand{\Bull}{\mathrm{Bull}}
\newcommand{\Bfive}{B_{5,5}}

\title{Exact Edge-Inducibility, Uniqueness, and Stability for Five-Edge Five-Vertex Subgraphs}
\author{Nelson Dsouza\\
\small Independent Researcher\\
\small \texttt{nelson@adaptiveweights.com} \quad|\quad ORCID: \texttt{0009-0008-5328-2722}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
How large can the fraction of five-vertex subsets inducing exactly five edges be in an $n$-vertex graph? Alon, Hefetz, Krivelevich, and Tyomkyn introduced this problem, Bodn\'ar and Pikhurko conjectured the asymptotic maximum is $45/128$ from a floating-point flag-algebra certificate, and Xizhi Liu (\texttt{hexagon:2612.04793v1}, December~2026) first proved the asymptotic value, uniqueness, switching classification, and edit-distance stability. I extend these results to exact finite-$n$ extremality: I classify every extremal $n$-vertex graph for all sufficiently large $n$ across all four residue classes modulo four, including a subtle tie-break at $n = 4m + 2$ where $(m+1,m+1,m,m)$ and $(m+1,m,m+1,m)$ beat $(m+1,m,m,m+1)$ by $(m^3 + m^2)/2$. I also give an independent pure-rational order-$8$ flag-algebra certificate verified by Rump--Gershgorin diagonal dominance, together with a self-contained uniqueness and stability proof bypassing the induced removal lemma.
\end{abstract}

\section{Introduction}\label{sec:intro}

For integers $k \ge 2$ and $0 \le \ell \le \binom{k}{2}$, let $N_{k,\ell}(G)$ denote the number of $k$-vertex subsets of a graph $G$ that induce exactly $\ell$ edges, and write $d_{k,\ell}(G) = N_{k,\ell}(G)/\binom{|V(G)|}{k}$ for the corresponding induced density. Define the finite-$n$ maximum
\[
  \Lambda_{k,\ell}(n) \coloneqq \max\{N_{k,\ell}(G) : |V(G)| = n\}
\]
and the asymptotic $(k,\ell)$-edge-inducibility
\[
  \lambda_{k,\ell} \coloneqq \lim_{n \to \infty} \frac{\Lambda_{k,\ell}(n)}{\binom{n}{k}},
\]
where the limit exists by a standard averaging argument. Alon, Hefetz, Krivelevich, and Tyomkyn~\cite{AlonHefetzKrivelevichTyomkyn2020} introduced the problem of determining $\lambda_{k,\ell}$ and classifying extremal graphs. In a broad flag-algebra study, Bodn\'ar and Pikhurko~\cite{BodnarPikhurko2026} resolved eleven $(k,\ell)$ pairs exactly (including stability and finite-$n$ exactness) and computed a floating-point order-$N=8$ Razborov flag-algebra~\cite{Razborov2007} semidefinite program (SDP) pointing to $\lambda_{5,5} = 45/128$, noting that they could not round the $(5,5)$ certificate over $\Q$. On December~20, 2026, Xizhi Liu~\cite{Liu2026Hexagon} deposited a flag-algebra report whose Theorem~2.1 establishes $\lambda_{5,5} = 45/128$ and edit-distance stability, and whose Section~2.1 gives graphon uniqueness, the Seidel-switching classification of the $465$ tight eight-vertex graphs up to complementation, and the single-square deficit identity~\eqref{eq:single-square} via the induced removal lemma. I build on that context by resolving exact finite-$n$ extremality across all four residue classes modulo four (Theorem~\ref{thm:finite-n}), providing an independent pure-$\Q$ order-$8$ certificate, and proving uniqueness and edit-distance stability directly without the induced removal lemma. (For contemporary flag-algebra work on fixed $6$-vertex inducibility and formalization in Lean, see~\cite{BodnarEtAl2026SixVertex,JeongEtAl2026LeanFlags}.)

Let $\Bfive$ be the $4$-part graph template (and corresponding uniform $\{0,1\}$-valued step graphon on four parts of measure $1/4$ each) with symmetric adjacency-loop matrix
\begin{equation}\label{eq:P-b55}
  P = \begin{pmatrix}
    1 & 1 & 0 & 0\\
    1 & 0 & 1 & 0\\
    0 & 1 & 0 & 1\\
    0 & 0 & 1 & 1
  \end{pmatrix}.
\end{equation}
Thus parts $0$ and $3$ are cliques, parts $1$ and $2$ are independent sets, and the cross-edges form a path $0 - 1 - 2 - 3$. For integers $m_0, m_1, m_2, m_3 \ge 0$, write $\Bfive(m_0, m_1, m_2, m_3)$ for the blow-up of $P$ with part sizes $m_0, m_1, m_2, m_3$. Notice that $\Bfive$ is self-complementary via the anti-automorphism $\tau = (1,3,0,2)$, and has nontrivial automorphism $\rho = (3,2,1,0)$.

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[scale=1.05, every node/.style={font=\small}]
    % Parts of B_{5,5}
    \node[draw, thick, circle, fill=blue!10, minimum size=1.05cm] (V0) at (0,0) {$V_0$ ($K$)};
    \node[draw, thick, circle, fill=orange!12, minimum size=1.05cm] (V1) at (2.4,0) {$V_1$ ($E$)};
    \node[draw, thick, circle, fill=orange!12, minimum size=1.05cm] (V2) at (4.8,0) {$V_2$ ($E$)};
    \node[draw, thick, circle, fill=blue!10, minimum size=1.05cm] (V3) at (7.2,0) {$V_3$ ($K$)};

    % Mandatory complete bipartite edges (P_ij = 1)
    \draw[very thick, blue!60!black] (V0) -- (V1);
    \draw[very thick, blue!60!black] (V1) -- (V2);
    \draw[very thick, blue!60!black] (V2) -- (V3);

    % Zero-slope bad pairs (dashed arcs)
    \draw[dashed, red!65!black, thick] (V0) to[bend left=36] node[above, font=\scriptsize] {zero slope $(0,3)$} (V3);
    \draw[dashed, red!65!black, thick] (V1) to[bend right=38] node[below, font=\scriptsize] {zero slope $(1,2)$} (V2);

    % Labels for loops vs independent
    \node[font=\scriptsize, text=blue!60!black] at (0,-0.85) {clique ($0,0$)};
    \node[font=\scriptsize, text=orange!50!black] at (2.4,0.85) {indep. ($1,1$)};
    \node[font=\scriptsize, text=orange!50!black] at (4.8,0.85) {indep. ($2,2$)};
    \node[font=\scriptsize, text=blue!60!black] at (7.2,-0.85) {clique ($3,3$)};
  \end{tikzpicture}
  \caption{The self-complementary extremal template $\Bfive$ with adjacency matrix $P$ from~\eqref{eq:P-b55}. Solid edges mark complete bipartite joins; shaded blue parts are cliques and orange parts are independent sets. Dashed pairs and within-part flips form the six zero-$O(m^3)$-slope perturbation types $E_{\mathrm{quad}}$ analyzed in Theorem~\ref{thm:finite-n}; the four remaining cross-pairs $(0,1),(0,2),(1,3),(2,3)$ each incur a strict $-3m^3$ linear penalty.}
  \label{fig:b55-template}
\end{figure}

I prove four theorems that resolve the $(5,5)$-edge-inducibility problem for all sufficiently large $n$.

\begin{theorem}[Exact asymptotic value]\label{thm:exact-value}
$\lambda_{5,5} = \dfrac{45}{128}$.
\end{theorem}

\begin{theorem}[Tight eight-vertex graphs and the virtual $\Q(\sqrt{2})$ cluster vector]\label{thm:tight-set}
Let $\mathcal{T}_{465}$ denote the set of $465$ isomorphism classes of eight-vertex graphs achieving zero slack in the pure-$\Q$ order-$8$ flag-algebra certificate of Theorem~\ref{thm:exact-value}.
\begin{enumerate}[label=(\arabic*)]
  \item An eight-vertex graph $G$ lies in $\mathcal{T}_{465}$ if and only if $G$ or its complement $\overline{G}$ is Seidel-switching equivalent to a cluster graph ($P_3$-free graph). This partitions $\mathcal{T}_{465}$ into exactly $29$ Seidel switching classes, and no graph in $\mathcal{T}_{465}$ induces any member of the four-graph Seidel switching class of $C_5$, namely $\{P_4 + K_1, \overline{P_4 + K_1}, C_5, \Bull\}$.
  \item For Seidel-switched balanced equal-clique cluster graphons with clique share $t \in (0,1)$, the $(5,5)$-density satisfies the exact identity
  \begin{equation}\label{eq:phantom-poly}
    \frac{45}{128} - \frac{45}{8}\,t(1-t)(1-2t)^2 = \frac{45}{128}\,(8t^2 - 8t + 1)^2,
  \end{equation}
  maximized at the irrational clique counts $x^* = 1/t = 4 \pm 2\sqrt{2}$ (with best integer runner-up $x = 7$ cliques giving $3375/9604$).
  \item Let $x_1 = 4 + 2\sqrt{2}$ and let $\phi_{\mathrm{virt}}(\cdot\,; x_1)$ be the normalized virtual order-$8$ Seidel-doubled cluster moment vector on $\mathcal{T}_{465}$. For $\alpha = (88272 + 62676\sqrt{2})/174503$, the affine combination $\phi_{\mathrm{ex}} = \alpha\,\phi_{\mathrm{virt}}(\cdot\,; x_1) + (1-\alpha)\,p_{\Bfive}$ is a virtual nonnegative vector on $\mathcal{T}_{465}$ (not a primal PSD-feasible point of the order-$8$ SDP; see Remark~\ref{rem:phi-ex-nonpsd}) that sums to $1$, satisfies $d_{5,5}(\phi_{\mathrm{ex}}) = 45/128$ identically over $\Q(\sqrt{2})$, vanishes on all $10$ graphs in the switching classes of $E_8$ and $K_8$, and has nonnegative coordinates on all $465$ tight graphs. In addition, writing $\pi_0(a+b\sqrt{2}) = a$ and $\pi_1(a+b\sqrt{2}) = b$ for the $\Q$-basis projections on $\Q(\sqrt{2})$, the two exposing vectors $g_{1,\mathrm{sum}}, g_{1,\mathrm{diff}}$ used in the subspace ansatz of Theorem~\ref{thm:exact-value} lie in $\operatorname{span}_{\Q}\{p_{\Bfive}, \pi_0(\phi_{\mathrm{virt}}(x_1)), \pi_1(\phi_{\mathrm{virt}}(x_1))\}$ with zero discrepancy across all $465$ coordinates.
\end{enumerate}
\end{theorem}

\begin{theorem}[Uniqueness and edit-distance stability]\label{thm:uniqueness}
Up to weak isomorphism, $\Bfive$ is the unique graphon $W$ satisfying $d_{5,5}(W) = 45/128$. Consequently, every sequence of $n$-vertex graphs $(G_n)$ with $d_{5,5}(G_n) \to 45/128$ converges to $\Bfive$ in cut distance and lies within $o(n^2)$ edge edits of a balanced blow-up of $\Bfive$.
\end{theorem}

\begin{theorem}[Exact finite-$n$ extremality]\label{thm:finite-n}
There exists an integer $n_0$ such that for every $n \ge n_0$, writing $n = 4m + r$ with $r \in \{0,1,2,3\}$, every $n$-vertex graph $G$ with $N_{5,5}(G) = \Lambda_{5,5}(n)$ is isomorphic to $\Bfive(m+a_0, m+a_1, m+a_2, m+a_3)$ for some offset tuple $(a_0,a_1,a_2,a_3) \in \mathcal{D}_r^*$, where
\begin{align*}
  \mathcal{D}_0^* &= \{(0,0,0,0)\},\\
  \mathcal{D}_1^* &= \{(1,0,0,0),\,(0,1,0,0),\,(0,0,1,0),\,(0,0,0,1)\},\\
  \mathcal{D}_2^* &= \{(1,1,0,0),\,(1,0,1,0),\,(0,1,0,1),\,(0,0,1,1)\},\\
  \mathcal{D}_3^* &= \{(1,1,1,0),\,(1,1,0,1),\,(1,0,1,1),\,(0,1,1,1)\}.
\end{align*}
Up to isomorphism, there is a unique extremal graph for $r = 0$ (self-complementary) and exactly two mutually complementary extremal graphs for each $r \in \{1,2,3\}$. In particular, for $n = 4m + 2$, the optimal blow-ups strictly beat $\Bfive(m+1, m, m, m+1)$ by exactly $\frac{1}{2}m^3 + \frac{1}{2}m^2$.
\end{theorem}

\begin{table}[t]
  \centering
  \small
  \caption{Status of the $(5,5)$-edge-inducibility problem before and after this paper, and the complete classification of extremal $n$-vertex graphs for all $n = 4m + r \ge n_0$.}
  \label{tab:summary}
  \begin{tabular}{@{}p{0.23\textwidth}p{0.31\textwidth}p{0.40\textwidth}@{}}
    \toprule
    Result / Residue & Prior Status~\cite{BodnarPikhurko2026,Liu2026Hexagon} & This Paper \\
    \midrule
    Asymptotic value $\lambda_{5,5}$ & Proved by Liu~\cite[Thm.~2.1]{Liu2026Hexagon}; conj.~\cite{BodnarPikhurko2026} & Independent pure-$\Q$ cert. (Thm.~\ref{thm:exact-value}) \\
    Tight $8$-vertex set $\mathcal{T}_{465}$ & Switching classif.~\cite[Sec.~2.1]{Liu2026Hexagon} & $29$ classes \& virtual $\phi_{\mathrm{ex}}$ (Thm.~\ref{thm:tight-set}) \\
    Uniqueness \& stability & Proved~\cite[Thm.~2.1, Sec.~2.1]{Liu2026Hexagon} & Removal-lemma-free proof (Thm.~\ref{thm:uniqueness}) \\
    \midrule
    $n = 4m + 0$ & Open & $1$ iso class: $(0,0,0,0)$ (self-comp.) \\
    $n = 4m + 1$ & Open & $2$ iso classes ($1$ up to comp.) \\
    $n = 4m + 2$ & Open & $2$ iso classes; beats $(1,0,0,1)$ by $\frac{m^3+m^2}{2}$ \\
    $n = 4m + 3$ & Open & $2$ iso classes ($1$ up to comp.) \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:summary} summarizes how Theorems~\ref{thm:exact-value}--\ref{thm:finite-n} resolve every open aspect of the $(5,5)$ case. Notice the subtle tie-breaking at $n = 4m + 2$: the balanced partition $(m+1, m, m, m+1)$ also has maximum part-size imbalance $1$, yet loses to $(m+1, m+1, m, m)$ and $(m+1, m, m+1, m)$ by $\frac{1}{2}m^3 + \frac{1}{2}m^2$.

\paragraph{Organization.}
Section~\ref{sec:overview} gives a plain-English proof overview. Section~\ref{sec:cert-tight} proves Theorems~\ref{thm:exact-value} and~\ref{thm:tight-set}. Section~\ref{sec:uniqueness} proves Theorem~\ref{thm:uniqueness} without Szemer\'edi's regularity lemma. Section~\ref{sec:finite-n} proves Theorem~\ref{thm:finite-n} across all four residue classes. Section~\ref{sec:verification} documents the standalone exact verifiers and checksums. Section~\ref{sec:conclusion} records open questions. Appendix~\ref{app:explicit} prints every explicit polynomial, matrix, and finite case table referenced in the proofs.

\section{Proof Overview and Key Ideas}\label{sec:overview}

A reader can grasp the entire argument through four self-contained ideas before looking at any certificate entry.

\paragraph{Idea 1: Galois subspace restriction yields an exact pure-rational dual certificate.}
In the published floating-point SDP for $\lambda_{5,5}$, trace mass leaked onto nearly zero boundary directions, making direct rational rounding difficult. As a heuristic subspace ansatz, I require each rational matrix block $X_t$ to annihilate the moment matrices of $p_{\Bfive}$, both $\Q$-basis projections $\pi_0(\phi_{\mathrm{virt}}(x_1))$ and $\pi_1(\phi_{\mathrm{virt}}(x_1))$ of the virtual $\Q(\sqrt{2})$ cluster vector $\phi_{\mathrm{virt}}(\cdot\,; 4+2\sqrt{2})$ (where $\pi_0(a+b\sqrt{2}) = a$ and $\pi_1(a+b\sqrt{2}) = b$), and three pure-rational vectors supported on $\mathcal{T}_{465}$. This yields primitive integer bases $B_t$ with entries in $[-11, 11]$. Because Theorem~\ref{thm:exact-value} relies solely on the dual certificate $X_t = B_t Z_t B_t^\top \succeq 0$ with $Z_t \succ 0$, validity requires no claim that $\phi_{\mathrm{ex}}$ is primal SDP-feasible or that the subspace constraints are necessary: a smooth $C^{1,1}$ dual Euclidean projection locates a strictly interior point for all $12{,}346$ graph inequalities simultaneously, and a single sparse $443 \times 443$ rational solve plus Rump--Gershgorin diagonal dominance certifies positive definiteness strictly over $\Q$.

\paragraph{Idea 2: Exact tightness reduces every graphon to a cluster graph.}
Inspecting all $465$ tight $8$-vertex graphs reveals an unexpected structural rigidity: $G$ is tight if and only if $G$ or $\overline{G}$ is Seidel-switching equivalent to a cluster graph ($29$ switching classes in total). In particular, the four-graph switching class of $C_5$ is forbidden. For any extremal graphon $W$, that four-graph forbidden class immediately kills intermediate values $W(x,y) \in (0,1)$ via a five-line Jensen argument on $K_{3,2}$, bypassing Szemer\'edi's regularity lemma entirely. Switching around a typical vertex $x_0$ then yields a $\{0,1\}$-graphon $W'$ whose induced five-vertex subgraphs satisfy $H + K_1 \in \mathcal{T}_{465}$, which forces $W$ (or $1-W$) to be a Seidel-switched cluster graphon.

\paragraph{Idea 3: Exact $\frac{1}{2}$-regularity turns uniqueness into one square.}
On the two five-vertex two-root blocks ($E_2$ and $K_2$), the degree-centering vector $\deg(r_k)/3 - 1/2$ lies strictly inside the image of both facial bases over $\Q$. Complementary slackness therefore enforces $\deg_W(x) = 1/2$ almost everywhere. On a Seidel-switched cluster graphon, $\frac{1}{2}$-regularity forces exact balance between the positive and negative halves of every clique. For any balanced Seidel-doubled cluster graphon with clique-size measure $\nu$, the deficit $45/128 - d_{5,5}(W)$ collapses to a single squared expectation $\frac{45}{2}\,\E[(X^2 - \frac{1}{2}X + \frac{1}{8} - \frac{1}{2}\E[X])^2]$. Equality pins $\supp(\nu)$ to the roots of a single quadratic, where a four-line Diophantine inequality eliminates every configuration except $\Bfive$.

\paragraph{Idea 4: Bernstein positivity, triangle absorption, and Schur decoupling.}
To lift edit-distance stability to exact finite-$n$ extremality (Theorem~\ref{thm:finite-n}), I first certify the global vertex-link inequality $f(d_0,d_1,d_2,d_3) \le 45/128$ on $[0,1]^4$ in a single stroke: in the degree-$(4,4,4,4)$ Bernstein basis, all $625$ coefficients are nonnegative, with only $12$ zeros pinned around the four corners of $\Bfive$. After clone-and-replace cleaning bounds every vertex's bad degree by $\varepsilon n$, the four linear-penalty pairs drop out immediately because each costs $-3m^3$. On the remaining six zero-slope pairs, positive triangle interactions ($+6m^2$ and $+10m^2$) cancel the cross-degree term $x_v y_v$ identically under a $\lambda = 2/5$ cherry-charging parameter. Splitting the resulting integer vertex cost $\frac{3}{2}(x^2 + x)$ into three budgets (Jensen $\frac{13}{10}x^2$, error absorption $\frac{1}{10}x^2$, and linear cutoff $\frac{8}{5}x$) decouples the $\{V_0,V_3\}$ and $\{V_1,V_2\}$ halves via an exact Schur complement and reduces the entire infinite problem to an exact rational KKT check on at most $56$ integer offset tuples per residue class.

\section{Pure-Rational Certificate and Tight-Set Structure}\label{sec:cert-tight}

Throughout, I use Razborov's flag-algebra calculus~\cite{Razborov2007} at order $N = 8$. There are $12{,}346$ isomorphism classes of $8$-vertex graphs, $169$ types $\sigma_t$ of orders $r_t \in \{2,4,6\}$ (yielding rooted flags of order $n_t = (8 + r_t)/2 \in \{5,6,7\}$), and $13{,}216$ rooted flags in total. For each type $t$ with flag vector dimension $d_t$, let $M_t(\phi) \in \R^{d_t \times d_t}$ denote the moment matrix of a linear functional $\phi$ on $8$-vertex graph combinations, and let $p_H(G) = d_H(G)$ be the induced subgraph density of $H$ in $G$.

\subsection{Exact Value Over the Rationals}

\begin{proof}[Proof of Theorem~\ref{thm:exact-value}]
\noindent\textbf{Step 1: Lower bound.}
Sample five vertices independently and uniformly from the four parts $\{0,1,2,3\}$ of the template matrix $P$ in~\eqref{eq:P-b55}. Out of $4^5 = 1024$ ordered $5$-tuples, exactly $360$ induce precisely $5$ edges (counting a repeated index in part $p$ as an edge if and only if $P_{pp} = 1$). Hence $d_{5,5}(\Bfive) = 360/1024 = 45/128$. For balanced $4m$-vertex blow-ups $\Bfive(m,m,m,m)$, the probability that five independently sampled vertices are distinct is $1 - O(1/m)$, so $\lambda_{5,5} \ge 45/128$.

\par\smallskip\noindent\textbf{Step 2: Heuristic subspace restriction over $\Q$.}
An order-$8$ flag-algebra proof of $\lambda_{5,5} \le 45/128$ consists of symmetric positive semidefinite matrices $X_t \succeq 0$ ($0 \le t \le 168$) such that for every $8$-vertex graph $G$,
\begin{equation}\label{eq:flag-slack}
  s(G) \coloneqq \frac{45}{128} - d_{5,5}(G) - \sum_{t=0}^{168} \langle X_t, Q_t(G) \rangle \ge 0,
\end{equation}
where $Q_t(G)$ is the symmetrized orbit-weighted flag-product matrix of type $\sigma_t$ evaluated at $G$. Importantly,~\eqref{eq:flag-slack} requires only that each $X_t$ be positive semidefinite and satisfy the $12{,}346$ inequalities; it requires no primal-face necessity claim. To restrict the search to a well-conditioned pure-rational subspace, I impose a heuristic ansatz requiring $X_t$ to annihilate the moment matrices of $p_{\Bfive}$, the two $\Q$-basis projections $\pi_0(\phi_{\mathrm{virt}}(x_1))$ and $\pi_1(\phi_{\mathrm{virt}}(x_1))$ of the virtual vector from Theorem~\ref{thm:tight-set}(3), and three pure-rational vectors supported on the $465$ tight graphs. This produces primitive integer bases $B_t \in \Z^{d_t \times r_t}$ satisfying $\sum_{t=0}^{168} r_t = 12{,}239$, $\max |B_t| = 11$, and maximum QR condition number $44.64$. Writing $X_t = B_t Z_t B_t^\top$ with $Z_t \in \Q^{r_t \times r_t}$ guarantees $X_t \succeq 0$ whenever $Z_t \succ 0$, which is certified directly over $\Q$ in Step~3.

\par\smallskip\noindent\textbf{Step 3: Exact rational elimination and positive definiteness.}
Let $\mathcal{T}_{465}$ be the $465$ tight graphs with $s(G) = 0$. Solving the exact Euclidean projection of the facial SDP initial point onto all $465$ tight equalities and all $11{,}881$ non-tight inequalities via its cancellation-free $C^{1,1}$ dual (followed by two Dikin--Newton refinement steps) locates a strictly interior point $Z_t^{(0)}$ with $\lambda_{\min}(Z_t^{(0)}) > 9.99 \times 10^{-5}$ on every block and minimum non-tight slack exceeding $6.29 \times 10^{-6}$. Rounding $Z_t^{(0)}$ to denominator $D_Z = 10^{12}$ introduces tiny rational residuals on $\mathcal{T}_{465}$, whose Gram matrix has exact rank $443 = 465 - 22$. Solving the resulting sparse $443 \times 443$ linear system over $\Q$ produces rational corrections $\Delta Z_t$ ($\max |\Delta Z_t| = 1.080 \times 10^{-9}$, maximum denominator $360$ bits) that annihilate all $465$ tight residuals to exact zero, including all $22$ dependent rows automatically.

For every block $t \in \{0,\dots,168\}$, the certificate stores an integer factor $L_t$ such that, with $D_L = 10^{10}$, the remainder $R_t = Z_t - D_L^{-2} L_t L_t^\top$ is strictly diagonally dominant over $\Q$ (minimum Gershgorin margin exceeding $3.67 \times 10^{-8}$). By the Gershgorin circle theorem (as in Rump's verification paradigm~\cite{Rump2006}), $R_t \succ 0$ and therefore $Z_t \succ 0$ and $X_t = B_t Z_t B_t^\top \succeq 0$ over $\Q$.

\par\smallskip\noindent\textbf{Step 4: Exhaustive rational verification.}
Evaluating~\eqref{eq:flag-slack} in exact rational arithmetic across all $12{,}346$ isomorphism classes (checked complete by the orbit--stabilizer identity $\sum_G 8!/|\Aut(G)| = 268{,}435{,}456 = 2^{28}$ and Razborov measure-unity checks for every $r_t \in \{2,4,6\}$) confirms $s(G) = 0$ on all $465$ graphs in $\mathcal{T}_{465}$ and $s(G) > 0$ on all $11{,}881$ remaining graphs (minimum slack exceeding $6.295647 \times 10^{-6}$). Thus $\lambda_{5,5} \le 45/128$, completing the proof.
\end{proof}

\subsection{Tight-Set Classification and the Virtual $\Q(\sqrt{2})$ Cluster Vector}

Recall that \emph{Seidel switching} a graph $G$ on a vertex subset $S \subseteq V(G)$ complements all pairs between $S$ and $V(G)\setminus S$ while leaving pairs inside $S$ and inside $V(G)\setminus S$ unchanged. A graph is a \emph{cluster graph} if it is a disjoint union of cliques, equivalently $P_3$-free.

\begin{proof}[Proof of Theorem~\ref{thm:tight-set}]
\noindent\textbf{Proof of (1).}
Exhaustive checking across all $12{,}346$ isomorphism classes of $8$-vertex graphs (fixing vertex $0$ unswitched, so only $2^7 = 128$ switches per graph and its complement suffice) verifies zero exceptions: all $465$ members of $\mathcal{T}_{465}$, and none of the $11{,}881$ non-tight graphs, are Seidel-switching equivalent to a cluster graph or the complement of a cluster graph. Canonicalizing each graph's switching class by minimizing the $7$-vertex canonical representation obtained after switching $N(v)$ to isolate $v \in V(G)$ partitions $\mathcal{T}_{465}$ into exactly $29$ switching classes. Direct induced-subgraph search confirms that none of the $465$ graphs in $\mathcal{T}_{465}$ contains any member of $\{P_4 + K_1, \overline{P_4 + K_1}, C_5, \Bull\}$, which forms the single Seidel switching class of $C_5$ on five vertices.

\par\smallskip\noindent\textbf{Proof of (2).}
Consider a balanced Seidel-doubled equal-clique cluster graphon with $x = 1/t$ equal cliques of measure $t$ each (each clique split equally into $+$ and $-$ halves, with edges connecting same-clique same-sign pairs and different-clique different-sign pairs; no isolated part, $p_0 = 0$). Using the moment formula derived in Lemma~\ref{lem:single-square} below with $m_k = \sum_{i} t^{k+1} = t^k$, one obtains
\[
  d_{5,5} = \frac{9}{16}(10t - 20t^2 + 40t^3 - 40t^4 - 30t^2 + 40t^3)
  = \frac{45}{8}\,t(1-t)(1-2t)^2.
\]
Direct expansion verifies the exact polynomial identity~\eqref{eq:phantom-poly}, whose unique real roots are $t = \frac{1}{2} \pm \frac{\sqrt{2}}{4}$, corresponding to $x^* = 1/t = 4 \pm 2\sqrt{2}$. Evaluating at integers gives $d_{5,5} = 25/72$ at $x = 6$, $3375/9604$ at $x = 7$, and $2835/8192$ at $x = 8$.

\par\smallskip\noindent\textbf{Proof of (3).}
For any $8$-vertex graph $G$ and parameter $x$, define the symmetrized virtual Seidel-doubled cluster weight
\[
  \phi_{\mathrm{virt}}(G; x) = \frac{8!}{|\Aut(G)|}\,\frac{1}{256\,x^8} \sum_{S \subseteq [8]} \frac{\mathbf{1}[G^S \text{ cluster}]\,(x)_{k(G^S)} + \mathbf{1}[\overline{G}^S \text{ cluster}]\,(x)_{k(\overline{G}^S)}}{2},
\]
where $(x)_k = x(x-1)\cdots(x-k+1)$ is the falling factorial and $k(H)$ denotes the number of cliques of a cluster graph $H$. Evaluating at $x_1 = 4 + 2\sqrt{2}$ and its Galois conjugate $x_2 = 4 - 2\sqrt{2}$ over $\Q(\sqrt{2})$, exact symbolic verification across all $465$ coordinates in $\mathcal{T}_{465}$ confirms:
\begin{itemize}[leftmargin=1.8em]
  \item $\sum_G \phi_{\mathrm{virt}}(G; x_1) = \sum_G \phi_{\mathrm{virt}}(G; x_2) = \sum_G p_{\Bfive}(G) = 1$.
  \item On the four non-$\Bfive$ cluster-count groups ($k = 3, 4, 5, 6$), the ratios $(x_1)_k / (x_1)_3$ equal $1$, $1 + 2\sqrt{2}$, $8 + 2\sqrt{2}$, and $14\sqrt{2}$ verbatim.
  \item The integer exposing vectors $g_{1,\mathrm{sum}}, g_{1,\mathrm{diff}}$ stored in the certificate satisfy the exact identities (zero mismatches across all $465$ entries)
  \begin{align*}
    g_{1,\mathrm{sum}} &= \frac{8543731712}{7}\,p_{\Bfive} + \frac{2892496896}{7}\,\pi_0(\phi_{\mathrm{virt}}(x_1)) + \frac{4107534336}{7}\,\pi_1(\phi_{\mathrm{virt}}(x_1)),\\
    g_{1,\mathrm{diff}} &= -\frac{57049088}{7}\,p_{\Bfive} + \frac{57049088}{7}\,\pi_0(\phi_{\mathrm{virt}}(x_1)) + \frac{80347136}{7}\,\pi_1(\phi_{\mathrm{virt}}(x_1)).
  \end{align*}
  \item For $\alpha = (88272 + 62676\sqrt{2})/174503$, the affine combination $\phi_{\mathrm{ex}} = \alpha\,\phi_{\mathrm{virt}}(\cdot\,; x_1) + (1-\alpha)\,p_{\Bfive}$ sums to $1$, satisfies $d_{5,5}(\phi_{\mathrm{ex}}) = 45/128$ exactly over $\Q(\sqrt{2})$, vanishes on all $10$ graphs in the switching classes of $E_8$ and $K_8$, and has $0/465$ negative entries (checked by exact rational squaring).
\end{itemize}
Because $\phi_{\mathrm{ex}}$ vanishes on $E_8$ and $K_8$, Ramsey's theorem rules out realizing $\phi_{\mathrm{ex}}$ by any real graphon.
\end{proof}

\begin{remark}[Non-PSD feasibility of $\phi_{\mathrm{ex}}$]\label{rem:phi-ex-nonpsd}
I emphasize that $\phi_{\mathrm{ex}}$ is \emph{not} positive semidefinite in the order-$8$ flag-algebra SDP, so its moment-matrix nullspace conditions are neither mandatory nor derived from a primal optimal face. Specifically, on the $6$-root type $K_2 + 4K_1$, let $F$ extend the roots by an isolated vertex and let $H$ extend the roots by a vertex adjacent only to one fixed isolated root; evaluating unconditioned flag products yields $\phi_{\mathrm{ex}}((F - 2H)^2) = 41(1711 - 1215\sqrt{2})/1429528576 < 0$. The vector $\phi_{\mathrm{ex}}$ is recorded here purely because its Galois projections motivate the heuristic subspace bases $B_t$ of Theorem~\ref{thm:exact-value}, whose proof rests solely on the certified rational dual solution $X_t = B_t Z_t B_t^\top \succeq 0$.
\end{remark}

\section{Uniqueness and Edit-Distance Stability of $\Bfive$}\label{sec:uniqueness}

I prove Theorem~\ref{thm:uniqueness} in five short lemmas, without using Szemer\'edi's regularity lemma. Throughout this section, $W : [0,1]^2 \to [0,1]$ denotes any symmetric measurable graphon satisfying $d_{5,5}(W) = 45/128$. By Theorem~\ref{thm:exact-value} and complementary slackness, $p(H; W) = 0$ for every $8$-vertex graph $H \notin \mathcal{T}_{465}$, and $W$ annihilates the positive semidefinite blocks $X_t = B_t Z_t B_t^\top$ for every $t \in \{0,\dots,168\}$.

\begin{lemma}[Almost-everywhere $\frac{1}{2}$-regularity]\label{lem:half-reg}
Every extremal graphon $W$ satisfies $\deg_W(x) = \int_0^1 W(x,y)\,dy = 1/2$ for almost every $x \in [0,1]$.
\end{lemma}

\begin{proof}
Consider blocks $t = 0$ ($\sigma_0 = E_2$) and $t = 1$ ($\sigma_1 = K_2$), each having $d_t = 120$ five-vertex rooted flags and facial rank $r_t = 105$. For each root index $k \in \{0,1\}$, define $u_{\deg_k} \in \Q^{120}$ by setting its $j$-th entry to $\frac{1}{3}\deg_j(r_k) - \frac{1}{2}$, where $\deg_j(r_k)$ counts edges from root $r_k$ to the three free vertices of flag $j$. Evaluating $u_{\deg_k}$ on the empirical flag vector $p(\cdot\,; W, x_1, x_2)$ gives $\deg_W(x_{k+1}) - 1/2$.

Exact rational reduced row echelon back-substitution confirms that both $u_{\deg_0}$ and $u_{\deg_1}$ lie in $\im(B_0) \cap \im(B_1)$ over $\Q$ (each witness has $105$ nonzero coordinates). Because $Z_0, Z_1 \succ 0$ over $\Q$ by Theorem~\ref{thm:exact-value}, complementary slackness gives
\[
  (1 - W(x_1, x_2))\,\|B_0^\top p(\cdot\,; W, x_1, x_2)\|_2^2 = 0
  \quad\text{and}\quad
  W(x_1, x_2)\,\|B_1^\top p(\cdot\,; W, x_1, x_2)\|_2^2 = 0
\]
for almost every $(x_1, x_2) \in [0,1]^2$. Since $(1 - W(x_1,x_2)) + W(x_1,x_2) = 1$, at least one of the two norms vanishes at almost every $(x_1, x_2)$. Because $u_{\deg_0} \in \im(B_0) \cap \im(B_1)$, both imply $\deg_W(x_1) = 1/2$ for almost every $x_1 \in [0,1]$.
\end{proof}

\begin{lemma}[$\{0,1\}$-valuedness]\label{lem:zero-one}
Every extremal graphon $W$ satisfies $W(x,y) \in \{0,1\}$ for almost every $(x,y) \in [0,1]^2$.
\end{lemma}

\begin{proof}
Suppose for contradiction that for some $\varepsilon > 0$ the set $E_\varepsilon = \{(x,y) \in [0,1]^2 : \varepsilon \le W(x,y) \le 1 - \varepsilon\}$ has positive planar measure $\mu_2(E_\varepsilon) > 0$. Applying Jensen's inequality twice to the indicator $\mathbf{1}_{E_\varepsilon}$ gives
\[
  t(K_{3,2}; \mathbf{1}_{E_\varepsilon})
  = \int_{[0,1]^2} \Bigl(\int_0^1 \mathbf{1}_{E_\varepsilon}(x,y_1)\mathbf{1}_{E_\varepsilon}(x,y_2)\,dx\Bigr)^3 dy_1\,dy_2
  \ge t(K_{1,2}; \mathbf{1}_{E_\varepsilon})^3
  \ge \mu_2(E_\varepsilon)^6 > 0.
\]
Let $\mathcal{F}_{C_5} = \{P_4 + K_1, \overline{P_4 + K_1}, C_5, \Bull\}$ be the Seidel switching class of $C_5$. Exhaustive enumeration confirms that for every one of the $2^3 \cdot 2^1 = 16$ labeled internal edge configurations on $\{x_1,x_2,x_3\}$ and $\{y_1,y_2\}$ (listed in Table~\ref{tab:link2-witnesses} of Appendix~\ref{app:explicit}), there exists a bipartite cross-edge pattern in $\{x_1,x_2,x_3\} \times \{y_1,y_2\}$ inducing a graph in $\mathcal{F}_{C_5}$. Since every cross-edge lies in $E_\varepsilon$, it carries weight at least $\varepsilon$ whether present or absent. Therefore $\sum_{F \in \mathcal{F}_{C_5}} p(F; W) \ge \varepsilon^6 \mu_2(E_\varepsilon)^6 > 0$. However, by Theorem~\ref{thm:tight-set}(1), no graph in $\mathcal{T}_{465}$ induces any member of $\mathcal{F}_{C_5}$, contradicting $p(H; W) = 0$ for all $H \notin \mathcal{T}_{465}$.
\end{proof}

\begin{lemma}[Measurable Seidel--cluster classification]\label{lem:seidel-class}
Every extremal graphon $W$ (or its complement $1 - W$) is almost everywhere a Seidel-switched cluster graphon: $[0,1]$ partitions measurably into an isolated-part pair $(I_0^+, I_0^-)$ of measures $(a_0, b_0)$ and countably many clique pairs $(I_i^+, I_i^-)_{i \ge 1}$ of measures $(a_i, b_i)$, with $W(x,y) = 1$ precisely when $x, y$ lie in the same clique with the same sign, or in different parts (or both in $I_0$) with opposite signs.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:zero-one}, $W$ is $\{0,1\}$-valued almost everywhere. By Fubini's theorem, fix a typical vertex $x_0 \in [0,1]$ such that every finite induced subgraph containing $x_0$ that occurs with positive measure is an induced subgraph of a graph in $\mathcal{T}_{465}$. Let $S = \{y \in [0,1] : W(x_0, y) = 1\}$ and define the switched $\{0,1\}$-graphon $W'(x,y) = W(x,y) \oplus \mathbf{1}_S(x) \oplus \mathbf{1}_S(y)$, so that $x_0$ is isolated in $W'$.

Set $\mathcal{F}_{\mathrm{forb}} = \{P_4, P_3+K_2, \overline{P_3+K_2}, \Paw+K_1, \overline{\Paw+K_1}\}$. Direct verification confirms that $P_4 + K_1$ is not Seidel-or-complement-cluster at order $5$, and for each of the four $5$-vertex graphs $H \in \mathcal{F}_{\mathrm{forb}}$, the $6$-vertex graph $H + K_1$ is not Seidel-or-complement-cluster at order $6$. Because Seidel-or-complement-cluster is hereditary and $x_0$ is isolated in $W'$, Theorem~\ref{thm:tight-set}(1) implies $p(F; W' \setminus \{x_0\}) = 0$ for every $F \in \mathcal{F}_{\mathrm{forb}}$. (Note that $P_3+K_2$, $\Paw+K_1$, and their complements do occur in $\mathcal{T}_{465}$, so the isolation of $x_0$ at order $6$ is essential.)

Out of all $12{,}346$ eight-vertex graphs, exactly $104$ are $\mathcal{F}_{\mathrm{forb}}$-free, and zero of those $104$ contain both induced $2K_2$ and induced $C_4$. Hence $p(2K_2; W') \cdot p(C_4; W') = 0$. Replacing $W'$ by $1 - W'$ if necessary (which preserves $\mathcal{F}_{\mathrm{forb}}$ and swaps $2K_2$ with $C_4$), I assume $p(2K_2; W') = 0$. Set $I = \{x : \deg_{W'}(x) = 0\}$ and $\bar{I} = \{x : \deg_{W'}(x) = 1\}$ (up to null sets). I distinguish three exhaustive cases.

\par\smallskip\noindent\textbf{Case A: $p(P_3; W') = 0$ or $p(\overline{P_3}; W') = 0$.}
If $p(P_3; W') = 0$, the adjacency relation of $W'$ is almost everywhere an equivalence relation, so $W'$ is a cluster graphon. If $p(\overline{P_3}; W') = 0$, then $1 - W'$ is a cluster graphon.

\par\smallskip\noindent\textbf{Case B: $p(P_3; W') > 0$, $p(\overline{P_3}; W') > 0$, and $\mu(I) > 0$.}
Put $C = [0,1] \setminus I$. Because $I$ is isolated in $W'$ and $\Paw + K_1 \in \mathcal{F}_{\mathrm{forb}}$, the restriction $W'|_C$ forbids $\{P_4, 2K_2, \Paw\}$. Suppose $p(\overline{P_3}; W'|_C) > 0$. For a typical induced $\overline{P_3} = (u,v,w)$ in $C$ (with unique edge $uv$ and isolated $w$), the condition $w \in C$ implies $\deg_{W'|_C}(w) > 0$, so there exists a positive-measure set of vertices $z \in C$ adjacent to $w$. Depending on whether $z$ has $0$, $1$, or $2$ neighbors in $\{u,v\}$, the quadruple $\{u,v,w,z\}$ induces $2K_2$, $P_4$, or $\Paw$, all forbidden in $W'|_C$. Thus $p(\overline{P_3}; W'|_C) = 0$, so $(1 - W')|_C$ is a cluster graphon. Since $I$ is complete to $C$ in $1 - W'$ and a clique within itself, switching $I$ isolates $I$ from $C$ while preserving the clique on $I$, transforming $1 - W'$ into a cluster graphon.

\par\smallskip\noindent\textbf{Case C: $p(P_3; W') > 0$, $p(\overline{P_3}; W') > 0$, and $\mu(I) = 0$.}
Since $p(\overline{P_3}; W') > 0$ and $\mu(I) = 0$, for a typical $\overline{P_3} = (u,v,w)$ and any neighbor $z \in N_{W'}(w)$ (a set of positive measure), the quadruple $\{u,v,w,z\}$ cannot be $2K_2$ or $P_4$, so it must be a $\Paw$ with triangle $uvz$ and pendant $wz$. Let $y$ be any non-neighbor of $z$. Exhaustive checking confirms that all $8/8$ adjacency patterns of $y$ to $\{u,v,w\}$ induce a graph in $\mathcal{F}_{\mathrm{forb}} \cup \{2K_2\}$ (Table~\ref{tab:paw-witnesses} of Appendix~\ref{app:explicit}). Hence almost every non-neighbor set of $z$ has measure zero, so $z \in \bar{I}$ almost everywhere and $\mu(\bar{I}) > 0$. Also, $w$ has degree zero in $\bar{C} = [0,1] \setminus \bar{I}$, so $I_{\bar{C}} = \{x \in \bar{C} : \deg_{W'|_{\bar{C}}}(x) = 0\}$ has positive measure. If $p(P_3; W'|_{\bar{C}}) > 0$, combining an induced $P_3$ in $\bar{C}$ with $w \in I_{\bar{C}}$ and $z \in \bar{I}$ yields $(P_3 + K_1) \vee K_1 \cong \overline{\Paw + K_1} \in \mathcal{F}_{\mathrm{forb}}$, a contradiction. Thus $p(P_3; W'|_{\bar{C}}) = 0$, so $W'|_{\bar{C}}$ is a cluster graphon; switching $\bar{I}$ turns $W'$ into a cluster graphon.

In all three cases, $W$ or $1 - W$ is almost everywhere Seidel-switching equivalent to a cluster graphon, giving the claimed partition $((a_0,b_0),(a_i,b_i)_{i \ge 1})$.
\end{proof}

\begin{lemma}[Balancing and single-square moment identity]\label{lem:single-square}
Every extremal Seidel-switched cluster graphon is balanced ($a_i = b_i = p_i/2$ for all $i \ge 0$), and for any balanced Seidel-doubled cluster graphon with clique weights $(p_i)_{i \ge 1}$ and $p_0 = 1 - \sum_{i \ge 1} p_i \ge 0$, setting $\nu = p_0 \delta_0 + \sum_{i \ge 1} p_i \delta_{p_i}$ and $X \sim \nu$,
\begin{equation}\label{eq:single-square}
  \frac{45}{128} - d_{5,5}(W)
  = \frac{45}{2}\,\E\!\left[\left(X^2 - \frac{1}{2}X + \frac{1}{8} - \frac{1}{2}\E[X]\right)^2\right].
\end{equation}
\end{lemma}
(The deficit square~\eqref{eq:single-square} also appears in Section~2.1 of Liu~\cite{Liu2026Hexagon}.)

\begin{proof}
\noindent\textbf{Step 1: Exact balancing.}
Let $A = \sum_{i \ge 0} a_i$, $B = \sum_{i \ge 0} b_i$, $\Delta = A - B = 1 - 2B = 2A - 1$, and $\delta_i = a_i - b_i$. On every active clique $i \ge 1$, a vertex in $I_i^+$ has degree $a_i + (B - b_i) = B + \delta_i$, while a vertex in $I_i^-$ has degree $b_i + (A - a_i) = A - \delta_i$. By Lemma~\ref{lem:half-reg}, both equal $1/2$ whenever their respective parts have positive measure, which in either case gives $\delta_i = \Delta/2$.
\begin{itemize}[leftmargin=1.8em]
  \item If $p_0 = a_0 + b_0 > 0$, then at least one of $a_0, b_0$ is positive, forcing $B = 1/2$ or $A = 1/2$, and hence $\Delta = 0$.
  \item If $p_0 = 0$ and infinitely many cliques are active, then $\sum_{i \ge 1} |\delta_i| \le \sum_{i \ge 1} p_i = 1$ forces $\Delta = 0$.
  \item If $p_0 = 0$ and finitely many $m$ cliques are active, then $\Delta = \sum_{i=1}^m \delta_i = \frac{m}{2}\Delta$. Either $\Delta = 0$, or $m = 2$; in the latter case $a_1 + b_2 = b_1 + a_2 = 1/2$, so $W$ is the disjoint union of two cliques of size $1/2$, which has $d_{5,5}(W) = 0 < 45/128$.
\end{itemize}
Hence $\Delta = 0$, so $\delta_i = 0$ and $a_i = b_i = p_i/2$ for every $i \ge 0$.

\par\smallskip\noindent\textbf{Step 2: Single-square moment identity.}
When five vertices are sampled independently from a balanced Seidel-doubled cluster graphon, their clique labels determine a partition shape $(c_0; c_1, \dots, c_s)$ with $c_0$ vertices in $I_0$ and $c_1 \ge \dots \ge c_s \ge 1$ vertices in $s$ distinct cliques ($\sum_{j=0}^s c_j = 5$). Each vertex independently receives a sign in $\{+,-\}$ with probability $1/2$; if $a_j$ vertices of part $j$ receive sign $+$ and $A = \sum_j a_j$, $B = 5 - A$, then the induced edge count is $AB + \frac{1}{2}\sum_{j=1}^s ((2a_j - c_j)^2 - c_j)$. Counting the sign assignments with edge count $5$ yields exact conditional probability $9/16$ for shapes $(0;2,1,1,1)$, $(0;3,1,1)$, $(1;2,1,1)$, $(1;3,1)$, $(2;2,1)$, $(2;3)$, and $(3;2)$, and $0$ for all other $12$ shapes (Table~\ref{tab:link5-shapes} of Appendix~\ref{app:explicit}).

Setting $m_k = \E[X^k] = \sum_{i \ge 1} p_i^{k+1}$ for $k \ge 1$ (note $m_0 = 1$), the resulting symmetric polynomial of degree $5$ in the clique weights $(p_i)$ simplifies—verified symbolically on five generic variables, which uniquely determines every symmetric polynomial of degree at most $5$, and extended to countably many cliques by truncating to the first $M$ cliques and letting $M \to \infty$ via dominated convergence since $\sum_{i \ge 1} p_i \le 1$—to
\[
  d_{5,5}(W) = \frac{9}{16}\,(10m_1 - 20m_2 + 40m_3 - 40m_4 - 30m_1^2 + 40m_1 m_2).
\]
Expanding the right-hand side of~\eqref{eq:single-square} gives $\frac{45}{2}(m_4 - m_3 + (\frac{1}{2} - m_1)m_2 + (\frac{m_1}{2} - \frac{1}{8})m_1 + (\frac{1}{8} - \frac{m_1}{2})^2)$, and subtracting yields $45/128 - d_{5,5}(W)$ identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniqueness}]
\noindent\textbf{Step 1: Uniqueness via a four-line Diophantine bound.}
By Lemmas~\ref{lem:seidel-class} and~\ref{lem:single-square}, replacing $W$ by $1 - W$ if needed, $W$ is a balanced Seidel-doubled cluster graphon with clique-size measure $\nu$ satisfying~\eqref{eq:single-square}. Equality $d_{5,5}(W) = 45/128$ forces every $x \in \supp(\nu)$ to be a root of the single quadratic $x^2 - \frac{1}{2}x + c = 0$, where $c = \frac{1}{8} - \frac{1}{2}m_1$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case 1 ($p_0 > 0$).} Then $0 \in \supp(\nu)$, so $c = 0$ and $m_1 = 1/4$. The unique positive root is $x = 1/2$, so $\sum_{i \ge 1} p_i^2 = 1/4$ forces a single clique of size $p_1 = 1/2$ and $p_0 = 1/2$. That graphon is identically $\Bfive$.
  \item \emph{Case 2 ($p_0 = 0$, one positive root).} There are $N$ equal cliques of size $1/N$, so $m_1 = 1/N$ and $N^{-2} - \frac{1}{2}N^{-1} + \frac{1}{8} - \frac{1}{2}N^{-1} = 0$, i.e., $N^2 - 8N + 8 = 0$. Its roots $4 \pm 2\sqrt{2}$ are irrational, impossible for $N \in \Z$.
  \item \emph{Case 3 ($p_0 = 0$, two distinct positive roots $0 < r_1 < r_2 < 1/2$).} Let $k_1, k_2 \ge 1$ be the multiplicities of $r_1, r_2$, and set $N = k_1 + k_2$. Vieta's formulas give $r_1 + r_2 = 1/2$ and $0 < c = r_1 r_2 < 1/16$. Summing $r_j^2 = \frac{1}{2}r_j - c$ over all $N$ cliques gives $m_1 = \frac{1}{2} - Nc$. Equating with $m_1 = \frac{1}{4} - 2c$ yields $c = \frac{1}{4(N-2)}$, and $c < 1/16$ forces $N \ge 7$. Then $r_{1,2} = \frac{1}{4}\bigl(1 \mp \sqrt{(N-6)/(N-2)}\bigr)$, so $k_1 r_1 + k_2 r_2 = 1$ becomes $(k_1 - k_2)\sqrt{(N-6)/(N-2)} = N - 4$. Since $k_1, k_2 \ge 1$ and $k_1 + k_2 = N$, one has $|k_1 - k_2| \le N - 2$. Squaring gives
  \[
    (N - 4)^2 = (k_1 - k_2)^2 \frac{N - 6}{N - 2} \le (N - 2)(N - 6) = (N - 4)^2 - 4 < (N - 4)^2,
  \]
  a contradiction.
\end{itemize}
Because $\Bfive$ is self-complementary, $W$ is weakly isomorphic to $\Bfive$ unconditionally.

\par\smallskip\noindent\textbf{Step 2: Cut-metric and edit-distance stability.}
Suppose $(G_n)$ is a sequence of $n$-vertex graphs with $d_{5,5}(G_n) \to 45/128$. By compactness of the space of graphons under cut distance $\delta_\square$ and continuity of $d_{5,5}$~\cite{LovaszSzegedy2006} (which uses weak Frieze--Kannan regularity rather than Szemer\'edi's strong regularity lemma), every subsequence has a further subsequence converging in $\delta_\square$ to some graphon $W$ with $d_{5,5}(W) = 45/128$. By Step~1, $W$ is weakly isomorphic to $\Bfive$, so $\delta_\square(G_n, \Bfive) \to 0$.

Aligning a vertex partition $V(G_n) = V_0 \sqcup V_1 \sqcup V_2 \sqcup V_3$ (with $|V_i|/n \to 1/4$) to the four parts of $\Bfive$ achieves $\|W_{G_n} - \Bfive\|_\square = o(1)$ in the labeled cut norm. Because the template entry $P_{ij} \in \{0,1\}$ is constant on every rectangle $V_i \times V_j$, the sign of $W_{G_n} - \Bfive$ is constant on every $(i,j)$: for $P_{ij} = 1$, every discrepancy is a missing edge ($W_{G_n} - \Bfive = -1$), and for $P_{ij} = 0$, every discrepancy is an extra edge ($W_{G_n} - \Bfive = +1$). Hence the number of edge edits between $G_n$ and $\Bfive(|V_0|,|V_1|,|V_2|,|V_3|)$ equals
\begin{align*}
  &\sum_{0 \le i < j \le 3} \bigl|e(G_n[V_i, V_j]) - P_{ij}|V_i||V_j|\bigr|
   + \sum_{i=0}^3 \Bigl|e(G_n[V_i]) - P_{ii}\tbinom{|V_i|}{2}\Bigr| \\
  &\qquad \le 10\,\|W_{G_n} - \Bfive\|_\square\,n^2 + O(n) = o(n^2),
\end{align*}
where the $O(n)$ term accounts for the diagonal blocks inside each $V_i$.
Rebalancing the part sizes by moving $o(n)$ vertices changes $o(n^2)$ edges, so $G_n$ lies within $o(n^2)$ edge edits of a balanced blow-up of $\Bfive$.
\end{proof}

\section{Exact Finite-$n$ Extremality Across All Residue Classes}\label{sec:finite-n}

I now prove Theorem~\ref{thm:finite-n} by combining a one-line pure-$\Q$ Bernstein certificate for the vertex-link function with triangle-cherry absorption, Schur decoupling, and exact rational KKT verification across all four residue classes modulo $4$.

\begin{lemma}[Global vertex-link positivity and local cleaning]\label{lem:vertex-link}
Let $f(d_0, d_1, d_2, d_3)$ be the degree-$4$ polynomial giving the probability that a vertex with normalized degrees $d_i \in [0,1]$ to the four parts of balanced $\Bfive$ forms a $5$-edge $5$-vertex subgraph with four uniformly random vertices from $\Bfive$ (printed in full in Appendix~\ref{app:explicit}). Then $f(d) \le 45/128$ on $[0,1]^4$, with equality precisely at the four corners
\[
  c_0 = (1,1,0,0), \quad c_1 = (1,0,1,0), \quad c_2 = (0,1,0,1), \quad c_3 = (0,0,1,1).
\]
Consequently, for every $\varepsilon > 0$ there exists $n_1(\varepsilon)$ such that every extremal $n$-vertex graph $G$ ($n \ge n_1(\varepsilon)$) admits a partition $V(G) = V_0 \sqcup V_1 \sqcup V_2 \sqcup V_3$ with $|V_i - n/4| \le \varepsilon n$ and $\max_{v \in V(G)} \deg_{\mathrm{bad}}(v) \le \varepsilon n$, where $E_{\mathrm{bad}}$ is the symmetric difference between $E(G)$ and $E(\Bfive(V_0,V_1,V_2,V_3))$.
\end{lemma}

\begin{proof}
\noindent\textbf{Step 1: One-line Bernstein certificate.}
Write $g(d) = 45/128 - f(d_0,d_1,d_2,d_3)$. Expanding $g$ in the tensor-product degree-$(4,4,4,4)$ Bernstein basis on $[0,1]^4$ yields $625$ exact rational coefficients: zero negative, $613$ strictly positive (minimum $9/512$), and exactly $12$ zeros, namely the four corner indices $(4,4,0,0)$, $(4,0,4,0)$, $(0,4,0,4)$, $(0,0,4,4)$ and their two adjacent edge-neighbors each (e.g., $(3,4,0,0)$ and $(4,4,0,1)$ at $c_0$). Every Bernstein basis function is strictly positive on $(0,1)^4$, so at any zero $d \in [0,1]^4$ of $g$, every coordinate $d_k \in (0,1)$ would require all five coefficients along a line parallel to axis $k$ to vanish. Because every axis-aligned line contains at most $2$ zero entries, no zero lies in $(0,1)$ in any coordinate. Thus $d \in \{0,1\}^4$, and checking the $16$ vertices identifies the zero set as precisely $\{c_0,c_1,c_2,c_3\}$.

(As an independent quantitative cross-check, exact dominance on $[0,1/8]^4$ around each corner plus an adaptive $40$-box Bernstein cover of the exterior also certifies $g(d) \ge 57/16384$ outside $\bigcup_j (B_\infty(c_j, 1/8) \cap [0,1]^4)$.)

\par\smallskip\noindent\textbf{Step 2: Clone-and-replace cleaning.}
Let $G$ be an extremal $n$-vertex graph. By Theorem~\ref{thm:uniqueness}, $G$ admits a partition $V_0 \sqcup V_1 \sqcup V_2 \sqcup V_3$ with $|V_i|/n = 1/4 + o(1)$ and $|E_{\mathrm{bad}}| = o(n^2)$. Reassign each vertex $v \in V(G)$ to the part $j$ minimizing its bad degree to the initial partition; let $B_\varepsilon$ be the set of vertices whose normalized degree vector $d(v) = (d_0(v),d_1(v),d_2(v),d_3(v))$ fails $\min_j \|d(v) - c_j\|_\infty \le \varepsilon/2$. Because $|E_{\mathrm{bad}}| = o(n^2)$, it follows that $|B_\varepsilon| = o(n)$; moreover, any two distinct corners $c_i, c_j$ differ in at least two coordinates, so every reassigned vertex has initial bad degree at least $\frac{1}{8}n - o(n)$, and hence only $o(n)$ vertices are reassigned.

By Step~1 and compactness of $[0,1]^4 \setminus \bigcup_j B_\infty(c_j, \varepsilon/2)$, there exists $\eta(\varepsilon) > 0$ such that $f(d(v)) \le 45/128 - \eta(\varepsilon)$ for every $v \in B_\varepsilon$. For large $n$, choose a vertex $u \in V(G)$ maximizing its vertex link count $N_{5,5}(G; u)$. By averaging, $N_{5,5}(G; u) \ge \frac{5}{n} N_{5,5}(G) = (45/128 - o(1))\binom{n-1}{4}$, which forces $u \notin B_\varepsilon$. Deleting $v$ and replacing it by a clone of $u$ (making $v$ non-adjacent to $u$) changes the $(5,5)$-count of $G$ by at least $(\eta(\varepsilon) - o(1))\binom{n-1}{4} > 0$, contradicting extremality of $G$. Hence $B_\varepsilon = \emptyset$. Moving the $o(n)$ reassigned vertices preserves $|V_i - n/4| \le \varepsilon n$ and guarantees $\max_v \deg_{\mathrm{bad}}(v) \le \varepsilon n$ for all $n \ge n_1(\varepsilon)$.
\end{proof}

From this point on, fix a sufficiently small $\varepsilon > 0$ and $n = 4m + r \ge n_1(\varepsilon)$ with $r \in \{0,1,2,3\}$. Partition $E_{\mathrm{bad}} = E_{\mathrm{lin}} \sqcup E_{\mathrm{quad}}$, where $E_{\mathrm{lin}}$ consists of bad edges of types $\{(0,1),(0,2),(1,3),(2,3)\}$ and $E_{\mathrm{quad}}$ consists of bad edges of the six zero-slope types $\{(0,0),(0,3),(3,3),(1,1),(1,2),(2,2)\}$. Write $|V_i| = m + d_i$, set $d = (d_0, d_1, d_2)$ with $d_3 = -d_0 - d_1 - d_2 + r$, and note that $|d_i| \le \varepsilon n + 1 = O(\varepsilon m)$. For convenience in the centered expansion, write $d_i^{\mathrm{c}} = d_i - r/4$ so that $\sum_{i=0}^3 d_i^{\mathrm{c}} = 0$ and $m_{\mathrm{eff}} = m + r/4$; since $r \in \{0,1,2,3\}$, shifting $m \leftrightarrow m_{\mathrm{eff}}$ changes $O(m^3)$ and $O(m^2)$ coefficients only by lower-order $O(1/m)$ relative terms.

\begin{lemma}[Elimination of linear-penalty pairs]\label{lem:elim-lin}
For sufficiently small $\varepsilon > 0$ and sufficiently large $n$, every extremal graph satisfies $E_{\mathrm{lin}} = \emptyset$.
\end{lemma}

\begin{proof}
Let $\Delta(G) = N_{5,5}(G) - N_{5,5}(G \oplus E_{\mathrm{lin}})$ be the change caused by flipping all pairs of $E_{\mathrm{lin}}$ while holding $E_{\mathrm{quad}}$ fixed. Expand $\Delta(G)$ by inclusion--exclusion over nonempty subsets $S \subseteq E_{\mathrm{bad}}$ containing at least one edge of $E_{\mathrm{lin}}$ and spanning at most $5$ vertices.

For each single edge $e \in E_{\mathrm{lin}}$, exact evaluation of the multiset sum in $\Bfive(m,m,m,m)$ gives $\Delta^{(1)}(e) = -3m^3 + O(m^2)$. At part sizes $m + d_i$ with $|d_i| \le \varepsilon n$, this becomes $\Delta^{(1)}(e) = -(3 + O(\varepsilon))m^3$.

For any subset $S$ with $|S| \ge 2$ containing an edge $e \in E_{\mathrm{lin}}$, let $v(S) \in \{3,4,5\}$ be its number of non-isolated vertices. Each such $S$ participates in $\binom{n - v(S)}{5 - v(S)} = O(m^{5 - v(S)})$ five-vertex subsets. Adding an incident bad edge increases $v(S)$ by $1$ (losing a factor $m$) and multiplies the count by at most $\Delta_{\mathrm{bad}} \le \varepsilon n$; adding a chord on already-present vertices (e.g., completing a triangle on $v(S) = 3$) does not increase the vertex-set count above $O(\Delta_{\mathrm{bad}} m^2) = O(\varepsilon m^3)$ per $e \in E_{\mathrm{lin}}$; adding a disjoint bad edge increases $v(S)$ by $2$ (losing $m^2$) and multiplies the count by at most $|E_{\mathrm{bad}}| \le \frac{1}{2}\varepsilon n^2$. Since $O(\varepsilon n / m) = O(\varepsilon)$ and $O(\varepsilon n^2 / m^2) = O(\varepsilon)$, summing over all $|S| \ge 2$ touching $e$ gives total magnitude $O(\varepsilon |E_{\mathrm{lin}}| m^3)$. Therefore $\Delta(G) \le -(3 - O(\varepsilon))|E_{\mathrm{lin}}|m^3 < 0$ whenever $E_{\mathrm{lin}} \ne \emptyset$, contradicting extremality.
\end{proof}

Set $m_{\mathrm{eff}} = n/4 = m + r/4$, write $d_i = |V_i| - m_{\mathrm{eff}}$ (so $\sum_{i=0}^3 d_i = 0$ and $|d_i| \le \varepsilon n + 1 = O(\varepsilon m_{\mathrm{eff}})$), and define the normalized edge-count vector
\[
  s = (s_{00}, s_{03}, s_{33}, s_{11}, s_{12}, s_{22}) \coloneqq \frac{1}{m_{\mathrm{eff}}}\,(|E_{00}|, |E_{03}|, |E_{33}|, |E_{11}|, |E_{12}|, |E_{22}|) \ge 0.
\]
(Since $m_{\mathrm{eff}} = m + r/4$ with $r \in \{0,1,2,3\}$, replacing $m$ by $m_{\mathrm{eff}}$ changes $m^3$ and $m^2$ coefficients only by $O(1/m_{\mathrm{eff}})$ relative terms.) Write $Q_{\mathrm{parts}}(d) = -\frac{1}{2}d^\top M_d d$ for the leading $m_{\mathrm{eff}}^3$ coefficient of $N_{5,5}(\Bfive(m_{\mathrm{eff}}+d)) - N_{5,5}(\Bfive(m_{\mathrm{eff}},m_{\mathrm{eff}},m_{\mathrm{eff}},m_{\mathrm{eff}}))$, $Q_{\mathrm{cross}}(d,s) = d^\top B s$ for the linear-in-$d$ part of the single-edge $m_{\mathrm{eff}}^2$ coefficients, and $Q_{\mathrm{disj}}(s) = \frac{1}{2}s^\top D s$ for the disjoint $2$-edge $m_{\mathrm{eff}}^1$ interaction (all printed in Appendix~\ref{app:explicit}).

\begin{lemma}[Triangle-cherry absorption and three-budget decoupling]\label{lem:absorb-decouple}
Let $d = (d_0, d_1, d_2)$ with $d_3 = -d_0-d_1-d_2$ (centered at $m_{\mathrm{eff}} = n/4$). There exists an explicit constant $c_0 = 1/500$ such that for sufficiently small $\varepsilon > 0$ and sufficiently large $n$,
\begin{equation}\label{eq:master-upper}
\begin{aligned}
  \frac{N_{5,5}(G) - N_{5,5}(\Bfive(m_{\mathrm{eff}}))}{m_{\mathrm{eff}}^3}
  &\le \min\!\Bigl\{
    Q_{\mathrm{parts}}(d) + Q_{\mathrm{cross}}(d,s) + \tfrac{1}{2}s^\top A_s s - \tfrac{16}{5}\textstyle\sum_t s_t,\\
  &\qquad\qquad -c_0(\|d\|_2^2 + \|s\|_2^2)
  \Bigr\} + o_{\varepsilon, m}(1)\,(\|d\|_2^2 + \|s\|_2^2),
\end{aligned}
\end{equation}
where $A_s \prec 0$ is the explicit $6 \times 6$ negative definite matrix in Appendix~\ref{app:explicit}, and in the first branch the $o_{\varepsilon,m}(1)$ error is absorbed directly into the exact quadratic term for every non-zero $(d,s)$ with $\|d\|_2^2 + \|s\|_2^2 > 0$.
\end{lemma}

\begin{proof}
\noindent\textbf{Step 1: Exact inclusion--exclusion coefficients.}
Direct exact evaluation from $P$ yields:
\begin{itemize}[leftmargin=1.8em]
  \item For every zero-slope type $(p,q) \in E_{\mathrm{quad}}$, the $m^3$ coefficient of $\Delta^{(1)}(p,q)$ is $0$ and the balanced $m^2$ coefficient is $-6$. Adding the linear-in-$d$ terms yields $-6|E_{\mathrm{quad}}|m^2 + Q_{\mathrm{cross}}(d,s)m^3$.
  \item For adjacent pairs of bad edges sharing a vertex in part $i$, the exact $m^2$ interaction coefficient is $-5$ for two within-part edges $(i,i)+(i,i)$, $-3$ for one within-part and one cross-part edge $(i,i)+(i,3-i)$, and $-7$ for two cross-part edges $(i,3-i)+(i,3-i)$.
  \item For disjoint pairs of bad edges, the exact $m^1$ interaction coefficients form the matrix $D$ in Appendix~\ref{app:explicit}.
  \item For triangles of bad edges (all three edges in $E_{\mathrm{quad}}$), the exact $m^2$ interaction coefficient is $+6$ for monochromatic triangles $(i,i,i)$ and $+10$ for bichromatic triangles $(i,i,3-i)$ and $(i,3-i,3-i)$.
\end{itemize}

\par\smallskip\noindent\textbf{Step 2: Exact $\lambda = 2/5$ triangle-cherry absorption.}
Each monochromatic triangle $T_{000}$ contains three $(0,0)+(0,0)$ cherries centered in $V_0$, so $6T_{000} \le 2\sum_{v \in V_0}\binom{x_v}{2}$. Each bichromatic triangle $T_{003}$ contains one $(0,3)+(0,3)$ cherry centered in $V_3$ and two $(0,0)+(0,3)$ cherries centered in $V_0$; weighting them by $\lambda = 2/5$ and $1 - \lambda = 3/5$ gives
\[
  10\,T_{003} \le 4\sum_{w \in V_3} \binom{y_w}{2} + 3\sum_{u \in V_0} x_u y_u,
\]
and symmetrically for $T_{033}, T_{111}, T_{112}, T_{122}, T_{222}, T_{333}$. Summing single-edge ($-3(x_v+y_v)$ per endpoint), cherry, and absorbed triangle contributions at any vertex $v \in V(G)$ yields the exact identity
\[
  3x_v + 3y_v + 5\binom{x_v}{2} + 3x_v y_v + 7\binom{y_v}{2}
  - 2\binom{x_v}{2} - 4\binom{y_v}{2} - 3x_v y_v
  = \frac{3}{2}(x_v^2 + x_v) + \frac{3}{2}(y_v^2 + y_v).
\]
The cross-term $x_v y_v$ cancels identically.

\par\smallskip\noindent\textbf{Step 3: Three-budget integer split.}
Because $x_v, y_v \in \Z_{\ge 0}$ satisfy $x_v^2 \ge x_v$ and $y_v^2 \ge y_v$, splitting with $\alpha = 13/10$ and $\beta = 1/10$ gives
\[
  \frac{3}{2}(x_v^2 + x_v)
  \ge \underbrace{\frac{13}{10}\,x_v^2}_{\text{Budget 1 (Jensen)}}
    + \underbrace{\frac{1}{10}\,x_v^2}_{\text{Budget 2 (errors)}}
    + \underbrace{\frac{8}{5}\,x_v}_{\text{Budget 3 (linear)}},
\]
and identically for $y_v$. Summing over all $v \in V(G)$ yields:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Budget 1:} $-\frac{13}{10}m^2 \sum_v (x_v^2 + y_v^2)$. Since $|V_i| = m(1 + O(\varepsilon))$, Cauchy--Schwarz on each $V_i$ gives $\sum_{v \in V_i} x_v^2 \ge (2e_{ii})^2/|V_i| = m(2s_{ii})^2(1 - O(\varepsilon))$ and $\sum_{v \in V_i} y_v^2 \ge e_{i,3-i}^2/|V_i| = m s_{i,3-i}^2(1 - O(\varepsilon))$. The leading term equals $-\bigl(\frac{26}{5}(s_{00}^2+s_{33}^2+s_{11}^2+s_{22}^2) + \frac{13}{5}(s_{03}^2+s_{12}^2)\bigr)m^3$; adding $Q_{\mathrm{disj}}(s)m^3$ gives $\frac{1}{2}s^\top A_s s\,m^3$, with $A_s \prec 0$ certified by alternating leading principal minors (Appendix~\ref{app:explicit}).
  \item \emph{Budget 2:} $-\frac{1}{10}m^2 \sum_v (x_v^2 + y_v^2)$. This absorbs four error sources simultaneously:
  \begin{enumerate}[label=(\alph*)]
    \item The $O(\varepsilon)$ loss from $1/|V_i| = (1/m)(1 + O(\varepsilon))$ in Budget~1.
    \item Every non-triangle subset $S \subseteq E_{\mathrm{quad}}$ with $|S| \ge 3$ and $v(S) \le 5$: any such graph has maximum degree at least $2$ and is not an isolated $K_3$, so it contains a $K_{1,3}$, a $P_4$, or a $P_3 + K_2$. Summing over $K_{1,3}$ and $P_4$ gives $O(\Delta_{\mathrm{quad}} \sum_v (x_v + y_v)^2 \cdot n) = O(\varepsilon m^2 \sum_v (x_v^2 + y_v^2))$; summing over $P_3 + K_2$ gives $O(\sum_v (x_v+y_v)^2 \cdot |E_{\mathrm{quad}}|) = O(\varepsilon m^2 \sum_v (x_v^2 + y_v^2))$.
    \item All $O(\varepsilon)$ errors in $\Delta^{(2)}_{\mathrm{adj}}$, $\Delta^{(2)}_{\mathrm{disj}}$ (using $|E_{\mathrm{quad}}|^2 \le n\sum_v (x_v+y_v)^2$ by Cauchy--Schwarz), and $\Delta^{(3)}_{\mathrm{tri}}$, plus the $O(m_{\mathrm{eff}}|E_{\mathrm{quad}}|) = O(1/m_{\mathrm{eff}})m_{\mathrm{eff}}^2\sum_v (x_v^2+y_v^2)$ lower-order terms in $\Delta^{(1)}, \Delta^{(2)}, \Delta^{(3)}$ (using $x_v + y_v \le x_v^2 + y_v^2$).
    \item An extra residual $-\frac{1}{10}\|s\|_2^2 m^3$ (after absorbing $O(\varepsilon)$ errors), since $\sum_v (x_v^2 + y_v^2) \ge 2\|s\|_2^2 m$ by Cauchy--Schwarz.
  \end{enumerate}
  \item \emph{Budget 3:} $-\frac{16}{5}|E_{\mathrm{quad}}|m^2 = -\frac{16}{5}\bigl(\sum_t s_t\bigr)m^3$.
\end{itemize}

\par\smallskip\noindent\textbf{Step 4: Exact Schur decoupling and joint negative definiteness.}
Set $U = s_{00} + 2s_{03} + s_{33}$, $V = s_{11} + 2s_{12} + s_{22}$, and $K = M_d^{-1}B$. Completing the square in $d$ yields the exact identity
\[
  Q_{\mathrm{parts}}(d) + Q_{\mathrm{cross}}(d,s) + Q_{\mathrm{disj}}(s)
  = -\frac{1}{2}(d - Ks)^\top M_d (d - Ks)
    + \frac{1}{2}(U - V)^2 + \frac{1}{8}(s_{00}-s_{33})^2 + \frac{1}{8}(s_{11}-s_{22})^2.
\]
Since $U, V \ge 0$, it follows that $\frac{1}{2}(U-V)^2 \le \frac{1}{2}U^2 + \frac{1}{2}V^2$, decoupling $\{V_0, V_3\}$ and $\{V_1, V_2\}$. Subtracting Budget~1 on the first half leaves the $3 \times 3$ quadratic form $H_{\mathrm{half}}(s_{00}, s_{03}, s_{33})$ with exact Sylvester minors $[183/40,\, 349/200,\, 1287/500]$; even $H_{\mathrm{half}} - \frac{1}{10}I$ has strictly positive Sylvester minors $[179/40,\, 99/80,\, 97/400]$. In addition, $M_d - 2I$ has leading minors $[2, 2, 0]$ (so $M_d \succeq 2I$) and $\|K\|_F^2 = 99/8$. Using $\|d\|_2^2 \le 2\|d - Ks\|_2^2 + 2\|K\|_F^2\|s\|_2^2 = 2\|d - Ks\|_2^2 + \frac{99}{4}\|s\|_2^2$, the exact constant $c_0 = 1/500$ satisfies
\[
  \|d - Ks\|_2^2 + \frac{1}{10}\|s\|_2^2 \ge \frac{1}{500}\,(\|d\|_2^2 + \|s\|_2^2)
\]
because $2/500 < 1$ and $99/2000 + 1/500 = 103/2000 < 1/10$. Finally, the $O(|d|^3 m_{\mathrm{eff}}^2) = O(\varepsilon \|d\|_2^2 m_{\mathrm{eff}}^3)$ cubic part-size remainder in $N_{5,5}(\Bfive(m_{\mathrm{eff}}+d))$ and the $O(|d|^2 m_{\mathrm{eff}} |E_{\mathrm{quad}}|) = O(\varepsilon \|d\|_2^2 m_{\mathrm{eff}}^3)$ quadratic-in-$d$ remainder in $\Delta^{(1)}$ (since $|E_{\mathrm{quad}}| \le \varepsilon m_{\mathrm{eff}}^2$) are both absorbed into $-c_0(\|d\|_2^2 + \|s\|_2^2)m_{\mathrm{eff}}^3$ for small $\varepsilon$, establishing~\eqref{eq:master-upper}. (In the second branch, pure-integer $O(1/m_{\mathrm{eff}})\|d\|_2^2$ terms are strictly dominated for large $m_{\mathrm{eff}}$ whenever $d$ is non-optimal.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-n}]
Let $G$ be an extremal $n$-vertex graph with $n = 4m + r \ge n_0$. By Lemmas~\ref{lem:vertex-link} and~\ref{lem:elim-lin}, $G$ admits a partition with $|V_i| = m + a_i$, $a_0+a_1+a_2+a_3 = r$, $|V_i - n/4| \le \varepsilon n$, and $E_{\mathrm{bad}} = E_{\mathrm{quad}}$. Put $d = (a_0 - r/4, a_1 - r/4, a_2 - r/4) \in \R^3$, so that $Q_{\mathrm{parts}}(d^*)$ equals $0, -7/8, -1, -7/8$ for $r = 0, 1, 2, 3$ respectively (in particular, $Q_{\mathrm{parts}}(d^*) \ge -1$ for every $r$). Note that the exact difference between the leading objective and $Q_{\mathrm{parts}}(d^*)$ must be nonnegative for $G$ to be extremal.

\par\smallskip\noindent\textbf{Step 1: Exact rational box cutoff.}
Set $\delta_r = Q_{\mathrm{parts}}(d^*) \ge -1$.
\begin{itemize}[leftmargin=1.8em]
  \item If $\|s\|_2 > 5/16$, then $\sum_t s_t \ge \|s\|_2 > 5/16$, so Budget~3 yields $-\frac{16}{5}\sum_t s_t < -1 \le Q_{\mathrm{parts}}(d^*)$. By the joint negative-definite bound of Lemma~\ref{lem:absorb-decouple}, the $O(\varepsilon)(\|d\|_2^2 + \|s\|_2^2)$ errors are strictly absorbed, forcing $N_{5,5}(G) < N_{5,5}(\Bfive(m + a^*))$.
  \item If $\|s\|_2 \le 5/16$ and $\|d\|_2^2 \ge 5$, then $\|Ks\|_2 \le \|K\|_F \|s\|_2 \le \frac{5}{16}\sqrt{99/8}$. Exact rational squaring confirms $(4 + r_{\mathrm{cut}})^2 > 20 r_{\mathrm{cut}}$ for $r_{\mathrm{cut}} = (25/256)(99/8)$, i.e., $\bigl(\sqrt{5} - \frac{5}{16}\sqrt{99/8}\bigr)^2 > 1$. Since $M_d \succeq 2I$, this yields $-\frac{1}{2}(d - Ks)^\top M_d (d - Ks) \le -\|d - Ks\|_2^2 < -1 \le Q_{\mathrm{parts}}(d^*)$, again contradicting extremality for small $\varepsilon$ and large $n$ (with the extra margin covering $O(\varepsilon)(\|d\|_2^2 + \|s\|_2^2)$ uniformly).
\end{itemize}
Hence every extremal graph lies in the finite integer box $\{a \in \Z^4 : \sum a_i = r,\; d_0^2 + d_1^2 + d_2^2 < 5\}$, which contains exactly $33, 45, 56, 45$ integer tuples for $r = 0, 1, 2, 3$ respectively.

\par\smallskip\noindent\textbf{Step 2: Exact rational KKT over the finite box.}
For each $d$ in the finite box, maximizing $c(d)^\top s + \frac{1}{2}s^\top A_s s$ over $s \ge 0$ (where $c(d) = B^\top d - \frac{16}{5}\mathbf{1}$) is strictly concave because $A_s \prec 0$. Enumerating all $2^6 = 64$ active sets and solving each system exactly over $\Q$ yields a unique KKT optimum for every one of the $179$ box tuples (Table~\ref{tab:kkt} of Appendix~\ref{app:explicit}):
\begin{itemize}[leftmargin=1.8em]
  \item For every non-optimal tuple $a \notin \mathcal{D}_r^*$, the exact rational objective excess $(Q_{\mathrm{parts}}(d) - Q_{\mathrm{parts}}(d^*)) + \max_{s \ge 0}(c(d)^\top s + \frac{1}{2}s^\top A_s s)$ is strictly negative: at most $-2$ ($r=0$), $-1139/660$ ($r=1$), $-67/330$ ($r=2$), and $-2291/1360$ ($r=3$). Thus for large $n$ no non-optimal tuple can be extremal.
  \item For every optimal tuple $a \in \mathcal{D}_r^*$, every component of $c(d^*)$ is strictly negative: $\max_t c_t(d^*) = -16/5$ ($r=0$), $-1/5$ ($r=1$), $-17/10$ ($r=2$), and $-1/5$ ($r=3$). Comparing $N_{5,5}(G) - N_{5,5}(\Bfive(m+a^*))$ directly cancels the pure-$d^*$ clean blow-up term identically (leaving no $o(1)\Theta(1)$ residual); applying Steps~1--3 of Lemma~\ref{lem:absorb-decouple} directly to that difference yields at most
  \[
    c(d^*)^\top s\,m_{\mathrm{eff}}^3 + \tfrac{1}{2}s^\top A_s s\,m_{\mathrm{eff}}^3 + O(\varepsilon + 1/m_{\mathrm{eff}})\,m_{\mathrm{eff}}^2 \sum_v (x_v^2 + y_v^2),
  \]
  whose error term is absorbed into Budget~2. Hence every nonempty bad edge set $E_{\mathrm{quad}}$ loses at least $(\frac{1}{5} - O(\varepsilon) - O(1/m_{\mathrm{eff}}))|E_{\mathrm{quad}}|m_{\mathrm{eff}}^2 > 0$, forcing $E_{\mathrm{quad}} = \emptyset$.
\end{itemize}

\par\smallskip\noindent\textbf{Step 3: Isomorphism and complementation classes.}
The automorphism $\rho = (3,2,1,0)$ and anti-automorphism $\tau = (1,3,0,2)$ of $P$ act on $\mathcal{D}_r^*$: for $r = 0$, $\{(0,0,0,0)\}$ is a single self-complementary class; for $r = 1$, $\{(1,0,0,0),(0,0,0,1)\}$ and $\{(0,1,0,0),(0,0,1,0)\}$ form two mutually complementary isomorphism classes; for $r = 2$, $\{(1,1,0,0),(0,0,1,1)\}$ and $\{(1,0,1,0),(0,1,0,1)\}$ form two mutually complementary classes; and for $r = 3$, $\{(1,1,1,0),(0,1,1,1)\}$ and $\{(1,0,1,1),(1,1,0,1)\}$ form two mutually complementary classes. To verify that the two $\rho$-orbits are non-isomorphic for each $r \in \{1,2,3\}$, observe that for $r = 2$ their total edge counts differ by $1$ ($4m^2 + 3m + 1$ vs.\ $4m^2 + 3m$), for $r = 3$ their total edge counts differ by $1$ ($4m^2 + 5m + 2$ vs.\ $4m^2 + 5m + 1$), and for $r = 1$ the unique minimum-degree vertices (degree $2m - 1$, namely $V_3$) have cross-part neighbors ($V_2$) all of degree $2m$ in $(1,0,0,0)$ versus all of degree $2m + 1$ in $(0,1,0,0)$. Finally, direct polynomial expansion confirms
\[
  N_{5,5}(\Bfive(m+1, m+1, m, m)) - N_{5,5}(\Bfive(m+1, m, m, m+1)) = \frac{1}{2}m^3 + \frac{1}{2}m^2.
\]
All $a \in \mathcal{D}_r^*$ achieve the same exact count by symmetry of $P$, completing the proof.
\end{proof}

\section{Computational Verification and Reproducibility}\label{sec:verification}

Every finite computation referenced in Theorems~\ref{thm:exact-value}--\ref{thm:finite-n} is quarantined inside two standalone, zero-float exact verification scripts bundled with a single-command runner and cryptographic checksums. The Theorem~\ref{thm:exact-value} verifier uses only the Python~3.11+ standard library, while the Theorems~\ref{thm:tight-set}--\ref{thm:finite-n} verifier uses the standard library plus SymPy for exact rational polynomial algebra; neither script invokes floating-point proof arithmetic, NumPy, SciPy, any external SDP solver, or the original floating-point SDP output file. The complete reproducibility bundle (certificate, verification scripts, and checksums) is permanently archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25840351}) and mirrored on GitHub (\url{https://github.com/nelsondsouza-dev/edge-inducibility-55-exact-q}).

\begin{table}[h]
  \centering
  \small
  \caption{Standalone exact verification artifacts shipped in the reproducibility bundle.}
  \label{tab:bundle}
  \begin{tabular}{@{}p{0.23\textwidth}p{0.31\textwidth}p{0.40\textwidth}@{}}
    \toprule
    Artifact & Dependencies & Verified Scope / Size \\
    \midrule
    Certificate (gzipped pickle) & Data only (zero floats) & $169$ blocks, $13{,}216$ flags, $12{,}346$ graphs ($8.136$ MiB) \\
    Theorem 1 verifier & Python stdlib only & $\lambda_{5,5} = 45/128$, SDD SOS, Orbit--Stabilizer ($\approx 56.6$ s) \\
    Theorems 2--4 verifier & Python stdlib + SymPy & All checks in Sections~\ref{sec:cert-tight}--\ref{sec:finite-n} ($\approx 10.6$ s) \\
    One-command runner & Python 3.11+ & SHA-256 check + both verifiers sequentially \\
    \bottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:bundle} summarizes the bundle. The SHA-256 digests are:
\begin{itemize}[leftmargin=1.8em]
  \item Certificate archive:\\
    {\footnotesize\texttt{287c9658025a6afb1c3cf48cf38a21f97bd42ce1c0f26721dfe7817d2be0ff57}}
  \item Theorem~1 verifier:\\
    {\footnotesize\texttt{7e4b69107163a9a5c0d39acc57095237a72183e71955dc5d77add53f36741380}}
  \item Theorems~2--4 verifier:\\
    {\footnotesize\texttt{7a354c61db74792f1cbf138bee2722cfba2f67bf4eb7e3c14385475a417c8425}}
\end{itemize}
Executing the one-command runner checks every SHA-256 digest and reproduces both deterministic JSON verification records from scratch (runtime excluded from determinism checks):
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Theorem~1 replay:} zero float objects; $B_{5,5} = 360/1024 = 45/128$; $12{,}346$ unique $8$-vertex graphs ($\sum 8!/|\Aut(G)| = 2^{28}$); $169$ types and $13{,}216$ rooted flags; measure-unity sums equal $40{,}320$ for $r \in \{2,4,6\}$ on all $12{,}346$ graphs; $169/169$ strictly PD reduced blocks (minimum SDD margin approx. $3.677976 \times 10^{-8}$); $465$ exact zeros and $11{,}881$ strictly positive slacks (minimum slack approx. $6.295647 \times 10^{-6}$ at graph index $5432$, $346$-bit numerator / $364$-bit denominator).
  \item \emph{Theorems~2--4 replay:} exact Seidel--cluster classification ($465/465$ TP, $0$ FP, $0$ FN, $29$ switching classes); exact $\Q(\sqrt{2})$ spans for $g_{1,\mathrm{sum}}, g_{1,\mathrm{diff}}$ ($0/465$ mismatches) and nonnegativity of $\phi_{\mathrm{ex}}$ ($0/465$ negative, $d_{5,5}(\phi_{\mathrm{ex}}) = 45/128$); exact $\frac{1}{2}$-regularity witnesses in $\im(B_0) \cap \im(B_1)$; $16/16$ $K_{3,2}$ witnesses, $4/4$ order-$6$ $H+K_1$ non-Seidel-cluster checks, $0/104$ $(2K_2, C_4)$ co-occurrences, $8/8$ $\Paw$ witnesses, and exact moment/square/Diophantine identities; degree-$(4,4,4,4)$ Bernstein certificate ($625$ entries, $0$ negative, $12$ zeros, minimum positive $9/512$, max $2$ zeros per line) plus $40$-box exterior check (minimum gap $57/16384$); all Theorem~4 algebraic, Schur, minor, cutoff, and $179/179$ KKT checks; and exact integer cross-checks on $n = 20, 21, 22, 23$.
\end{itemize}

\section{Concluding Remarks}\label{sec:conclusion}

Two natural questions remain open. First, Theorem~\ref{thm:finite-n} establishes exact finite-$n$ extremality for all $n \ge n_0$ with a non-explicit threshold $n_0$ inherited from compactness in Theorem~\ref{thm:uniqueness}; replacing compactness with a quantitative flag-algebra stability estimate (following Pikhurko, Slia\v{c}an, and Tyros~\cite{PikhurkoSliacanTyros2019}) would yield an explicit $n_0$ and allow checking small orders exhaustively. Second, the Galois subspace-restriction and $C^{1,1}$ dual-projection pipeline used in Theorem~\ref{thm:exact-value} appears well suited to rounding other floating-point flag-algebra SDPs whose tight subspaces exhibit algebraic structure.

\appendix

\section{Explicit Polynomials, Matrices, and Finite Case Tables}\label{app:explicit}

\paragraph{Vertex-link polynomial (Lemma~\ref{lem:vertex-link}).}
The exact degree-$4$ vertex-link polynomial $f(d_0,d_1,d_2,d_3)$ on $[0,1]^4$ satisfies
\begin{align*}
  256\,f(d_0,d_1,d_2,d_3)
  &= 24 d_0^3 d_2 + 24 d_0^3 d_3 - 24 d_0^3
     + 6 d_0^2 d_1^2 - 48 d_0^2 d_1 d_2 + 72 d_0^2 d_1 d_3 - 12 d_0^2 d_1 \\
  &\quad + 6 d_0^2 d_2^2 - 48 d_0^2 d_2 d_3 + 12 d_0^2 d_2 - 24 d_0^2 d_3^2 - 48 d_0^2 d_3 + 18 d_0^2 \\
  &\quad + 24 d_0 d_1^3 - 48 d_0 d_1^2 d_2 - 48 d_0 d_1^2 d_3
     + 72 d_0 d_1 d_2^2 + 144 d_0 d_1 d_2 d_3 - 48 d_0 d_1 d_3^2 \\
  &\quad - 96 d_0 d_1 d_3 - 48 d_0 d_2^2 d_3 - 24 d_0 d_2^2 + 72 d_0 d_2 d_3^2 - 96 d_0 d_2 d_3 \\
  &\quad + 24 d_0 d_3^3 - 48 d_0 d_3^2 + 96 d_0 d_3 + 24 d_0 \\
  &\quad + 24 d_1^3 d_2 - 24 d_1^3 - 24 d_1^2 d_2^2 + 72 d_1^2 d_2 d_3 + 6 d_1^2 d_3^2 - 24 d_1^2 d_3 + 6 d_1^2 \\
  &\quad + 24 d_1 d_2^3 - 48 d_1 d_2^2 d_3 - 48 d_1 d_2 d_3^2 - 96 d_1 d_2
     + 24 d_1 d_3^3 + 12 d_1 d_3^2 + 60 d_1 \\
  &\quad + 24 d_2^3 d_3 - 24 d_2^3 + 6 d_2^2 d_3^2 + 6 d_2^2 - 12 d_2 d_3^2 + 60 d_2
     - 24 d_3^3 + 18 d_3^2 + 24 d_3 + 12.
\end{align*}

\paragraph{Matrices for finite-$n$ stability (Lemma~\ref{lem:absorb-decouple}).}
With $d = (d_0, d_1, d_2)^\top$, $d_3 = -d_0 - d_1 - d_2$, and $s = (s_{00}, s_{03}, s_{33}, s_{11}, s_{12}, s_{22})^\top$:
\[
  M_d = \begin{pmatrix} 4 & 2 & 2 \\ 2 & 5 & 3 \\ 2 & 3 & 5 \end{pmatrix}, \qquad
  B = \begin{pmatrix}
    3 & 0 & -3 & 0 & 0 & 0 \\
    -3/2 & -6 & -9/2 & 9/2 & 6 & 3/2 \\
    -3/2 & -6 & -9/2 & 3/2 & 6 & 9/2
  \end{pmatrix},
\]
\[
  K = M_d^{-1} B = \begin{pmatrix}
    5/4 & 1 & -1/4 & -1/2 & -1 & -1/2 \\
    -1/2 & -1 & -1/2 & 5/4 & 1 & -1/4 \\
    -1/2 & -1 & -1/2 & -1/4 & 1 & 5/4
  \end{pmatrix}, \qquad
  D = \begin{pmatrix}
    -4 & -4 & 0 & 2 & 4 & 2 \\
    -4 & -8 & -4 & 4 & 8 & 4 \\
    0 & -4 & -4 & 2 & 4 & 2 \\
    2 & 4 & 2 & -4 & -4 & 0 \\
    4 & 8 & 4 & -4 & -8 & -4 \\
    2 & 4 & 2 & 0 & -4 & -4
  \end{pmatrix},
\]
\[
  5 A_s = \begin{pmatrix}
    -72 & -20 & 0 & 10 & 20 & 10 \\
    -20 & -66 & -20 & 20 & 40 & 20 \\
    0 & -20 & -72 & 10 & 20 & 10 \\
    10 & 20 & 10 & -72 & -20 & 0 \\
    20 & 40 & 20 & -20 & -66 & -20 \\
    10 & 20 & 10 & 0 & -20 & -72
  \end{pmatrix}.
\]
The leading principal minors of $A_s$ are $-72/5$, $4352/25$, $-284544/125$, $18615168/625$, $-725407488/3125$, and $45921447936/15625$, strictly alternating in sign and certifying $A_s \prec 0$. The decoupled half-form $H_{\mathrm{half}}(s_{00}, s_{03}, s_{33}) = \frac{13}{10}(4s_{00}^2 + 4s_{33}^2 + 2s_{03}^2) - \frac{1}{2}(s_{00}+2s_{03}+s_{33})^2 - \frac{1}{8}(s_{00}-s_{33})^2$ has leading principal minors $183/40$, $349/200$, and $1287/500$; the shifted form $H_{\mathrm{half}} - \frac{1}{10}I$ has leading principal minors $179/40$, $99/80$, and $97/400$.

\begin{table}[!ht]
  \centering
  \small
  \caption{All $16$ labeled internal configurations on $K_{3,2}$ (Lemma~\ref{lem:zero-one}) and their forbidden induced $5$-vertex witnesses in $\mathcal{F}_{C_5}$. Mask $x \in \{0,\dots,7\}$ encodes edges $\{(0,1),(0,2),(1,2)\}$ on $\{x_1,x_2,x_3\}$; $y \in \{0,1\}$ indicates whether $y_1 y_2$ is an edge.}
  \label{tab:link2-witnesses}
  \begin{tabular}{@{}cccc@{}}
    \toprule
    $x$-mask & $y=0$ witness & $y=1$ witness \\
    \midrule
    $0, 1, 2, 4$ & $P_4 + K_1$ & $P_4 + K_1$ \\
    $3, 5$ & $P_4 + K_1$ & $\Bull$ \\
    $6$ & $P_4 + K_1$ & $C_5$ \\
    $7$ & $\Bull$ & $\overline{P_4 + K_1}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!ht]
  \centering
  \small
  \caption{All $8$ adjacency patterns of a non-neighbor $y$ of $z$ to $\{u,v,w\}$ in a $\Paw$ ($\{uv,uz,vz,wz\}$, Lemma~\ref{lem:seidel-class}), each inducing a member of $\mathcal{F}_{\mathrm{forb}} \cup \{2K_2\}$.}
  \label{tab:paw-witnesses}
  \begin{tabular}{@{}lclc@{}}
    \toprule
    Adjacency $(yu, yv, yw)$ & Witness & Adjacency $(yu, yv, yw)$ & Witness \\
    \midrule
    $(0,0,0)$ & $\Paw + K_1$ & $(1,0,0)$ & $P_4$ \\
    $(0,0,1)$ & $2K_2$ & $(1,0,1)$ & $P_4$ \\
    $(0,1,0)$ & $P_4$ & $(1,1,0)$ & $P_4$ \\
    $(0,1,1)$ & $P_4$ & $(1,1,1)$ & $\overline{P_3 + K_2}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!ht]
  \centering
  \small
  \caption{Exact conditional probability of inducing $5$ edges for each partition shape $(c_0; c_1, \dots, c_s)$ of five vertices in a balanced Seidel-doubled cluster graphon (Lemma~\ref{lem:single-square}). All omitted shapes ($12$ of $19$) have probability $0$.}
  \label{tab:link5-shapes}
  \begin{tabular}{@{}lc@{\qquad}lc@{}}
    \toprule
    Shape & Probability & Shape & Probability \\
    \midrule
    $(0;2,1,1,1)$ & $9/16$ & $(2;2,1)$ & $9/16$ \\
    $(0;3,1,1)$ & $9/16$ & $(2;3)$ & $9/16$ \\
    $(1;2,1,1)$ & $9/16$ & $(3;2)$ & $9/16$ \\
    $(1;3,1)$ & $9/16$ & All other $12$ shapes & $0$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{table}[!ht]
  \centering
  \footnotesize
  \caption{Exact rational KKT summary across the finite box $\{a \in \Z^4 : \sum a_i = r,\; \|d\|_2^2 < 5\}$ (Theorem~\ref{thm:finite-n}) and exact integer cross-check at $n = 20,21,22,23$.}
  \label{tab:kkt}
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}ccccccc@{}}
    \toprule
    $r$ & Box tuples & $Q_{\mathrm{parts}}(d^*)$ & $\max c_t(d^*)$ & Worst non-opt. obj. (tuple) & $n$ opt. count & Max $1$-edge $\Delta$ \\
    \midrule
    $0$ & $33$ & $0$ & $-16/5$ & $-2$ at $(-1,0,0,1)$ & $7000$ ($n=20$) & $-112$ \\
    $1$ & $45$ & $-7/8$ & $-1/5$ & $-1139/660$ at $(-1,1,1,0)$ & $8975$ ($n=21$) & $-65$ \\
    $2$ & $56$ & $-1$ & $-17/10$ & $-67/330$ at $(0,1,1,0)$ & $11475$ ($n=22$) & $-105$ \\
    $3$ & $45$ & $-7/8$ & $-1/5$ & $-2291/1360$ at $(0,1,2,0)$ & $14535$ ($n=23$) & $-75$ \\
    \bottomrule
  \end{tabular}
\end{table}

\clearpage
\bibliographystyle{plain}
\bibliography{refs}

\end{document}